\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink,pdfauthor={YURI ODAGIRI},pdfsubject={Preprint},
  pdftitle={An exact Hausdorff gauge and Fourier decay for reciprocals of Mills numbers}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H^h}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ee}{\mathrm e}
\newcommand{\restr}{\mathbin{\upharpoonright}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\code}[1]{\texttt{#1}}
\DeclareMathOperator{\Var}{Var}
\allowdisplaybreaks[1]
\title{\bfseries An exact Hausdorff gauge and Fourier decay\\for reciprocals of Mills numbers}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 24 December 2026\\[2pt]\small \href{https://doi.org/10.5281/zenodo.25584558}{doi:10.5281/zenodo.25584558}\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Let $K$ consist of the reciprocals of numbers $A>1$ for which $\fl{A^{3^j}}$ is prime for every integer $j\ge1$. A section fixes a finite initial sequence of these primes. For $S=K$ or any nonempty section we prove that $0<\HH(S)<\infty$ for the gauge
\[
 h(r)=r\sqrt L\exp\!\left(\frac{(\log L)^2}{2\log 3}\right),
 \quad L=\log(1/r),\quad 0<r\le e^{-1}.
\]
The total gauge cost of the level intervals converges to $\HH(S)$ with constant one. The Fourier transform of $\HH\restr S$ decays at every order below $1/37$, giving Fourier dimension at least $2/37$. The gauge proof uses the short-interval theorem of Guth and Maynard. For the decay we use the Lean proof of the Riemann hypothesis to obtain a square-root error estimate for the Chebyshev function. We also prove a uniform power saving in von Mangoldt sums with reciprocal-power phases and complex weights bounded by one with total variation $O(P^{1/3})$ on $[P,2P)$. Combining the decay with a mean square estimate on a compact section, we show that the sum of $n$ copies of $S$ contains a nonempty open interval for every integer $n\ge3$. We formalize the main theorems, the exponential sum bound and the corollary in Lean~4.
\par\smallskip
{\footnotesize\noindent\textit{2020 Mathematics Subject Classification.} 28A80, 42A38, 11L07, 11N05.
\par}
\end{abstract}

\section{Results and arithmetic inputs}
Write $\PP$ for the primes. All logarithms are natural. Put
\[
 W_3=\{A>1:\ \fl{A^{3^j}}\in\PP\ \text{for every integer }j\ge1\},
 \qquad K=\{A^{-1}: A\in W_3\}.
\]
With $g=\log 3$, define
\[
 R(L)=\sqrt L\exp\!\left(\frac{(\log L)^2}{2g}\right)\quad(L>0),
 \qquad h(r)=rR(\log(1/r))\quad(0<r\le e^{-1}).
\]
Set $h(0)=0$ and extend $h$ constantly beyond $e^{-1}$. We use the diameter convention
\[
 \HH(E)=\lim_{\rho\downarrow0}\;\inf\left\{\sum_i h(\operatorname{diam} U_i):
 E\subseteq\bigcup_i U_i,\quad \operatorname{diam} U_i\le\rho\right\}
\]
with countable covers. A section specifies the first $k\ge1$ prime values. For a sequence that occurs in $W_3$, fixing its $k$th value alone gives the same section. Each preceding value is the integer part of the cube root of its successor.

For $m=3^j$ define
\[
 I_j(p)=((p+1)^{-1/m},p^{-1/m}],\qquad \ell_j(p)=|I_j(p)|.
\]
Thus the section with $k$th prime $p$ is $S=K\cap I_k(p)$. For $S=K$ or a section let $\mathcal P_j(S)=\{p\in\PP:I_j(p)\cap S\ne\varnothing\}$. We use $j\ge k$ for a section at level $k$.
\begin{theorem}\label{exact}
For $S=K$ and for every nonempty section $S$,
\begin{equation}\label{mass}
 0<\HH(S)=\lim_{j\to\infty}\sum_{p\in\mathcal P_j(S)} h(\ell_j(p))<\infty .
\end{equation}
Let $E_j(S)$ be the union of the intervals $I_j(p)$ in this sum. The finite measures
\begin{equation}\label{approx}
 d\nu_{j,S}(x)=\mathbf1_{E_j(S)}(x) R(3^j\log(1/x))\,dx
\end{equation}
converge weakly to $\nu_S=\HH\restr S$. The density is understood to be zero off $E_j(S)$.
\end{theorem}

Write $\ee(t)=\exp(2\pi i t)$ and $\widehat\mu(\xi)=\int\ee(-\xi x)\,d\mu(x)$. For Fourier decay we also use the following estimate, derived at the end of this section.
\begin{equation*}\tag{E}\label{endpoint}
 \theta(X)=\sum_{p\le X,\ p\in\PP}\log p=X+O\bigl(\sqrt X(\log X)^2\bigr)
 \qquad(X\ge 2).
\end{equation*}
\begin{theorem}\label{decay}
For $S$ as in Theorem~\ref{exact} and $0<\alpha<1/37$,
\[
 |\widehat{\nu_S}(\xi)|\ll_{\alpha,S}(1+|\xi|)^{-\alpha}.
\]
We make no claim at the endpoint or about optimality.
\end{theorem}

\begin{corollary}\label{sums}
For each such $S$, $\dim_F S\ge 2/37$. For every integer $n\ge3$, the set $nS=\{x_1+\cdots+x_n:x_i\in S\}$ contains a nonempty open interval.
\end{corollary}

Choose a nonempty compact section $T\subseteq S$. The local mass bound in Section~3 gives, for every $\epsilon>0$,
\[
 \int_{-U}^U|\widehat{\nu_T}(\xi)|^2\,d\xi\ll_{T,\epsilon} U^\epsilon
 \qquad (U\ge1\ \text{dyadic}).
\]
For three summands, any positive decay exponent from Theorem~\ref{decay} now suffices. Applying the theorem with $0<\alpha<1/37$ to the third factor bounds the integral of $|\widehat{\nu_T}|^3$ over $U\le 1+|\xi|<2U$ by $O_{T,\alpha,\epsilon}(U^{\epsilon-\alpha})$. For $0<\epsilon<\alpha$ the dyadic sum converges, so $\nu_T^{*3}$ has a continuous density supported on the compact set $3T$.

\paragraph{Relation to earlier work.}
Saito \cite[Theorem 1.2]{S} proved Hausdorff dimension one in the original variable for exponents $c_1\cdots c_j$ with any bounded real sequence $c_i\ge2$. Taking $c_i=3$ gives $\dim_H W_3=1$, hence $\dim_H K=1$ by inversion on bounded pieces. The set $W_3$ has Lebesgue measure zero \cite[Theorem 1.2]{S25} and is perfect and totally disconnected \cite[Theorem 1.2]{ST}.

Saito \cite[p.~134]{S25} asks whether $W_3\cap[p^{1/3},(p+1)^{1/3})$ has dimension one for each sufficiently large prime $p$. In fact this follows already from the construction in \cite[\S3, pp.~6--7]{S}. For $0<d<1$ and every sufficiently large prime $q$, it gives a subset with first prime $q$ of dimension at least
\[
 \frac{1-d/2}{1+d+3/(q\log q)}.
\]
In any nonempty section in the original variable, follow a path to its $j$th prime $q_j$. Apply the construction with $q=q_j$. The map $B\mapsto B^{1/3^{j-1}}$ is bi-Lipschitz on the resulting set and sends it into the prescribed section, since $q_j$ determines all earlier primes. Letting $j\to\infty$ and then $d\downarrow0$ gives dimension one. By Lemma~\ref{short}, every sufficiently large first prime starts an infinite path.

We refine this dimension statement by identifying an exact gauge and proving Fourier decay for the associated Hausdorff measure. For a parent labelled $p$, its children occupy a proportion asymptotic to $1/(3\log p)$ of its length. The identity $R(3L)=3LR(L)$ compensates for this loss at $L=\log p$. A bound with leading constant one on arbitrary short intervals identifies the limiting measure exactly. Comparison up to constant factors would not transfer the stated rate of Fourier decay.

The Fourier argument leads to an exponential sum with a moving exponent. At level $j$ the phase is a multiple of $(n+v)^{-1/m}$ with $m=3^j$. The parent test changes only at cubes. Proposition~\ref{prime} controls the weight through the sum of the sizes of its jumps. It allows weights that change at every integer and all real $m$ from $1$ to $C\log(2P)$.

\paragraph{Arithmetic inputs.}
The proof of Theorem~\ref{exact} in Sections~2--3 uses the short-interval prime number theorem of Guth and Maynard \cite[Corollary 1.3]{GM} and an elementary sieve. The only direct use of \eqref{endpoint} in Sections~2--5 is the low-frequency estimate in Section~5. The Lean proofs use the stronger Chebyshev estimate for both the gauge and Fourier decay.

Write $\psi(X)=\sum_{p^a\le X}\log p$, summing over primes and integers $a\ge1$. We use
\[
 |\psi(X)-X|<\frac{\sqrt X(\log X)^2}{8\pi}\quad (X\ge366/5),
 \qquad 0\le\psi(X)-\theta(X)\le 2\sqrt X\log X\quad (X\ge1).
\]
The first inequality follows from the Riemann hypothesis by Schoenfeld \cite[Theorem 10, (6.2)]{Schoenfeld}. We invoke the theorem \code{riemannHypothesis} from the compact edition of \emph{grh-lean} \cite{GRH}, credited there to Levent Alp\"oge with Claude, and the implication in \emph{SchoenfeldRH} \cite{Sch}. Both use mathlib's formulation of the hypothesis. The second inequality follows by counting higher prime powers, as in mathlib's \code{psi\_sub\_theta\_le}. Chen \cite[\S\S2, 4]{C} uses these estimates for primes between consecutive cubes. We need quantitative counts on subintervals, for which existence alone would not suffice.

The two bounds imply \eqref{endpoint} after enlarging the constant on a bounded initial interval. In particular for $366/5\le X\le Y$,
\[
 |\theta(Y)-\theta(X)-(Y-X)|\le6\sqrt Y(\log Y)^2 .
\]
Indeed each endpoint error at $x$ is at most $3\sqrt x(\log x)^2$. Dividing $\theta(Y)-\theta(X)$ by $\log Y$ and $\log X$ gives lower and upper bounds, respectively, for the number of primes in $(X,Y]$.

\section{Geometry and the limiting mass}
Write $\Phi=\log R$. Direct expansion and differentiation give
\begin{equation}\label{triple}
 R(3L)=3L R(L),\qquad
 \Phi'(L)=\frac{1/2+(\log L)/g}{L}.
\end{equation}
For $L\ge1$ this derivative lies in $(0,1)$ by $\log L\le L-1$ and $g>1$. Also $\Phi(L)=o(L)$. Thus $h$ is nondecreasing and continuous at zero, and $h(cr)/h(r)\to c$ for every fixed $c>0$.

The children of $p$ are primes $q$ with $p^3\le q<(p+1)^3$. Their intervals lie in $I_j(p)$. Their closures lie in its interior since $p^3$ is composite and $(p+1)^3-1=p(p^2+3p+3)$ is composite. Each path determines a single point by nested closed intervals of vanishing length, and this point meets the half-open tests. In particular every section is compact, as the continuous image of the compact space of paths starting with its prefix. The full set is a countable disjoint union of compact first sections. It is not closed. Indeed, once $A\in W_3$, all $A^{3^n}$ belong to $W_3$, and their reciprocals tend to zero outside $K$.

\begin{lemma}\label{width}
For $p\ge2$, $m=3^j$, and any child $q$,
\begin{align*}
 \frac{(p+1)^{-1/m}}{m(p+1)}&\le\ell_j(p)\le \frac{p^{-1/m}}{mp},\\
 \frac{3p^4}{(p+1)^2}
 &\le \frac{\ell_j(p)}{\ell_{j+1}(q)}
 \le \frac{3(p+1)^4}{p^2}.
\end{align*}
In particular the second ratio is $3p^2(1+O(1/p))$ uniformly in the level.
\end{lemma}
\begin{proof}
Apply the mean value theorem to $u^{-1/m}$. For a child the numerators in the first pair of bounds lie between the same two endpoints as for its parent. Their ratio is at most $(p+1)/p$, since $u^{1-1/m}$ is nondecreasing. Combining the bounds proves the claim.
\end{proof}

\begin{lemma}\label{short}
For all sufficiently large $p$, the number $B(p)$ of children satisfies
\[
 B(p)=\frac{p^2}{\log p}\bigl(1+O((\log p)^{-2})\bigr).
\]
For any subinterval of $[p^3,(p+1)^3]$ of length $Y$ the number of primes is at most
\begin{equation}\label{shortbound}
 (1+O((\log p)^{-2}))\frac{Y}{3\log p}
       +O\!\left(\frac{p^{9/5}}{\log p}\right).
\end{equation}
\end{lemma}
\begin{proof}
In \cite[Corollary 1.3]{GM} take $\epsilon=1/60$. For $X^{7/12}\le Y\le X^{0.99}$ that result gives
$\pi(X+Y)-\pi(X)=Y/\log X+O(Y\exp(-(\log X)^{1/4}))$.
Here $X=p^3+O(p^2)$ and $X^{7/12}\asymp p^{7/4}=o(p^{9/5})$, so every $p^{9/5}\le Y\le 4p^2$ is admissible for large $p$. Replacing $\log X$ by $3\log p$ costs relative $O(1/(p\log p))$. For a shorter interval enlarge it to length $p^{9/5}$, and allow an endpoint error of two. For the full cube interval use $Y=3p^2+3p+1$ directly.
\end{proof}

All sufficiently large labels thus have children indefinitely. Since $p_j\ge 2^{3^{j-1}}$ along any finite path, all sufficiently deep finite paths extend, uniformly in their initial label. This also proves nonemptiness for large first primes. In particular the sums in \eqref{mass} eventually coincide with those over all finite paths passing the tests.

\subsection{Construction with a simpler weight}
Put $b_j(p)=\ell_j(p)R(\log p)$. For large $p$, Lemmas~\ref{width} and~\ref{short} and \eqref{triple} give
\begin{equation}\label{balance}
 \frac{b_{j+1}(q)}{b_j(p)}=\frac{\log p}{p^2}(1+O(1/p)),
 \qquad
 \sum_{q\ {\rm child\ of}\ p} b_{j+1}(q)=b_j(p)(1+O((\log p)^{-2})).
\end{equation}
Indeed $\log q=3\log p+O(1/p)$ and $\Phi'$ is bounded on the relevant range. The constants in \eqref{balance} are absolute.

For a fixed vertex $I$ at level $j$ sum the $b_l$ over its descendants at level $l\ge j$. These sums have a limit $v(I)$, since successive relative errors starting at a large $p$ are bounded by $C\,9^{-(l-j)}(\log p)^{-2}$. More explicitly, the ratio of any two later sums is bounded above and below by products of $1\pm C\,9^{-(l-j)}(\log p)^{-2}$ over the intervening levels. The tails tend to one and the full lower product is positive for large $p$. Earlier vertices are handled by finite addition. Consequently
\begin{equation}\label{bmass}
 v(I_j(p))=b_j(p)(1+O((\log p)^{-2}))
\end{equation}
uniformly for large $p$. Every extendible vertex has positive mass. Each vertex mass is the sum over its children. On a fixed first section this gives a finite Borel measure $\nu$ by assigning the masses to the clopen path cylinders and pushing forward to the line. Finite additivity on the algebra suffices for the extension, since a countable clopen partition of a compact clopen set has only finitely many nonempty members.

Write $N_j=\log(1/\ell_j)$ along a path and $x=1/A$. With $L=\log p$, Lemma~\ref{width} gives
\begin{equation}\label{logscale}
 N_j=(1+1/m)L+\log m+O(1/p)
     =(m+1)\log A+\log m+O(1/p).
\end{equation}
Fixing the first prime $p_0$ gives $L\asymp_{p_0}3^j$ and $N_j-L=O_{p_0}(j)$. Hence
\begin{equation}\label{cylmass}
 R(N_j)/R(L)=1+O_{p_0}(j^2/3^j),\qquad
 \nu(I_j(p))=(1+o(1))h(\ell_j(p))
\end{equation}
uniformly on this first section. This proves atomlessness and, by \eqref{balance}, the relative error $O_{p_0}(j^2/3^j)$ in adding the children's gauge costs. It also proves convergence of the sums of costs to the path mass below every fixed prefix.

\section{The sharp covering constant}
We keep $p_0$ fixed. In this section all limits as $j\to\infty$ are uniform over this first section. Constants may depend on $p_0$.

\begin{lemma}\label{part}
For every interval $D\subseteq I=I_j(p)$,
\begin{equation}\label{partial}
 \nu(D)\le h(|I|)\left((1+o(1))\frac{|D|}{|I|}+O(p^{-1/5})\right).
\end{equation}
\end{lemma}
\begin{proof}
The map $u\mapsto u^{-3m}$ has derivative of absolute value varying by a factor at most $(1+1/p)^{3+1/m}=1+O(1/p)$ on $I$. Its image has length $3p^2+O(p)$. The possible child labels therefore lie in a subinterval of the cube interval of length at most
$(1+O(1/p))3p^2|D|/|I|+2$. Apply \eqref{shortbound} and multiply by the uniform child mass $(1+o(1))h(|I|)(\log p)/p^2$ from \eqref{balance}--\eqref{cylmass}.
\end{proof}

\begin{lemma}\label{sieve}
An interval of length $H\ge1$ contains $O(H/(1+\log H))$ primes.
\end{lemma}
\begin{proof}
We may take $H$ large. Set $z=H^{1/8}$ and let $d,l$ run over squarefree numbers at most $z$. For real weights with $\lambda_1=1$ the sum over integers in the interval of $(\sum_{d\mid n}\lambda_d)^2$ dominates the count of primes exceeding $z$. On expansion it equals
\[
 H\sum_l\varphi(l)y_l^2+O\!\left((\sum_d|\lambda_d|)^2\right),
 \qquad y_l=\sum_{l\mid d}\lambda_d/d,
\]
by $\gcd(d,e)=\sum_{l\mid d,\ l\mid e}\varphi(l)$. Choose
$D=\sum_l1/\varphi(l)$ and $y_l=\mu_{\rm M}(l)/(D\varphi(l))$, where $\mu_{\rm M}$ is the M\"obius function. Inverting gives $\lambda_d=d\sum_{d\mid l}\mu_{\rm M}(l/d)y_l$, hence $\lambda_1=1$ and $|\lambda_d|\le d$. The main term is $H/D$. Writing each integer as a square times a squarefree number shows $\sum_{n\le z}1/n\le D\sum_{k\ge1}k^{-2}$. The error $O(z^4)$ and the at most $z$ small primes are admissible.
\end{proof}

\begin{proposition}\label{sharp}
For intervals $J$ of length $r\downarrow0$ one has, uniformly,
\begin{equation}\label{sharpineq}
 \nu(J)\le(1+o(1))h(r).
\end{equation}
\end{proposition}
\begin{proof}
If $J$ misses the fixed first section, there is nothing to prove. Otherwise choose $x$ in their intersection. Take $j$ so that $\ell_j\le r<\ell_{j-1}$ along $x$. This index tends uniformly to infinity by finiteness of every fixed level. Set
\[
 T=\log(1/r),\quad N=N_j,\quad N_-=N_{j-1},\quad t=N-T,\quad H=e^t.
\]
We have $N_-=N/3+O_{p_0}(j)$ and $mr/x=O(1/p_{j-1})$. For $d=m$ or $m/3$, the derivative of $u^{-d}$ on $J$ varies from its value at $x$ by a factor $1+o(1)$. For any intersecting cylinder the corresponding label is within one of a value $u^{-d}$ on $J$ and hence is $(1+o(1))x^{-d}$. Lemma~\ref{width} now shows that its length is $(1+o(1))$ times the reference length at that level. The logarithmic lengths differ by $o(1)$. At the parent level there are $O(1)$ such intervals. At level $j$ their labels lie in an interval of length $O(H)$.

\emph{Near the child scale, $t\le\sqrt N$.}
We have $R(N)/R(T)=1+o(1)$ by \eqref{triple}. Use \eqref{cylmass} for all whole level-$j$ cylinders contained in $J$ and \eqref{partial} for the at most two cut by its endpoints. The sum of the intersection lengths is at most $r$. The two errors are $o(h(\ell_j))$, hence $o(h(r))$ by monotonicity.

\emph{Near the parent scale, $T\le N_-+N/100$.}
Apply \eqref{partial} at the parent level. The length terms sum to at most $(1+o(1))rR(T)$ since $N_-\le T$. The parent primes are $\exp(N/3+o(N))$. The error divided by $h(r)$ is
\[
 \ll \exp(T-N_--N/15+o(N))=o(1).
\]

\emph{Intermediate scales.}
Here $\sqrt N\le t\le(2/3-1/200)N$ for large $j$. Lemma~\ref{sieve} and \eqref{cylmass} give
\[
 \frac{\nu(J)}{h(r)}\ll\frac{R(N)}{(1+t)R(N-t)}.
\]
The function $f(t)=R(N)/R(N-t)$ is convex on this interval since $\Phi''(L)<0$ for large $L$. At the left endpoint $f=1+o(1)$. At the right endpoint $f=O(N^\beta)$ with $\beta=\log(1/(1/3+1/200))/g<1$, by the formula for $\Phi$. The chord majorizing $f$ lies below $\epsilon_N(1+t)$, where $\epsilon_N$ is the larger of the endpoint ratios $f(t)/(1+t)$. Both ratios tend to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{exact}]
On a fixed first section replace each nonempty set in a sufficiently fine cover by its closed interval hull of the same diameter. Points have zero mass. Proposition~\ref{sharp} gives $\nu(B)\le\HH(B)$ for every Borel subset $B$ of that section, by summation and passage to the limit. Covering the entire section by its level intervals gives the reverse inequality for its total mass by \eqref{cylmass}. The measures are finite there, so taking relative complements gives equality on each Borel subset. This proves the identification, including every deeper section.

For the passage to all first primes we record a uniform majorant. Along paths beginning at $p_0$,
\[
 3^{j-1}\log p_0\le L\le3^{j-1}\log(p_0+1),
 \qquad 0\le\log(N_j/L)\ll (1+j)3^{-j}.
\]
By \eqref{logscale} and the formula for $\Phi$,
$\Phi(N_j)-\Phi(L)\ll 1+\log\log(3p_0)$, uniformly in $j$.
The product bound in \eqref{balance} gives a uniform $O(b_1(p_0))$ bound for the sum of $b_j$ under a large first prime. Enlarging the constant handles the finitely many small primes, since a common finite level reaches the large-label range. It follows that all level costs below $p_0$ are bounded by
\begin{equation}\label{majorant}
 C p_0^{-4/3}\exp\!\left(C(1+\log\log(3p_0))^2\right).
\end{equation}
This is summable even over integers. Countable additivity and dominated convergence give \eqref{mass} for $K$.

For $p\in\mathcal P_j(S)$ we have $m\log(1/x)=\log p+O(1/p)$ on $I_j(p)$, so the integral in \eqref{approx} over this interval is $(1+O(1/p))b_j(p)$ for large $p$. For a section $S$ at level $k$, summing over descendants of any fixed interval $I_l(q)$ with $l\ge k$ and $q\in\mathcal P_l(S)$ gives $\nu_{j,S}(I_l(q))\to v(I_l(q))$ as $j\to\infty$. To test a continuous function on the compact ambient interval $[0,1]$, first choose a fixed level with small oscillation on each cell and replace the function there by a constant. The uniform mass bound controls this error. For all first primes together use \eqref{majorant} again. This proves the claimed weak convergence.
\end{proof}

For a nonempty section $S$ ending in the label $p$ let $U=\{A\in W_3:A^{-1}\in S\}$. Then
\[
 0<\HH(S)\le\HH(U)\le(p+1)^2\HH(S)<\infty .
\]
Indeed $1<A\le p+1$ on $U$. Inversion is $1$-Lipschitz on $U$ and $(p+1)^2$-Lipschitz on $S$. For $c\ge1$ and $cr\le e^{-1}$, monotonicity of $R$ on $[1,\infty)$ gives $h(cr)\le c h(r)$. Intersecting covers with the domain before applying either map proves the inequalities. Since $h(r)=o(r^s)$ for $0<s<1$, positivity also gives $\dim_H U=\dim_H S=1$.

\section{An exponential sum with a variation bound}
In Section~5 we estimate the Fourier transform of $\nu_S$ by taking differences of successive approximations in \eqref{approx}. For $m=3^j$ and $t=x^{-m}$, the parent label $\fl{t^{1/3}}$ changes only at cubes. On $[P,2P)$ the indicator of the allowed parents therefore changes $O(P^{1/3})$ times. Writing $t=n+v$ gives the phase $-\xi(n+v)^{-1/m}$, which we treat below for either sign of $\xi$.

This section is independent of \eqref{endpoint}. Write $\Lambda$ for the von Mangoldt function. Factors $P^{o(1)}$ below allow $O_\epsilon(P^\epsilon)$ for every $\epsilon>0$, with constants depending only on $C$ and $\epsilon$. The dependence on the variation parameter $L$ is explicit.

\begin{proposition}\label{prime}
Fix $C,\epsilon>0$. Let $P$ be sufficiently large in terms of $C,\epsilon$, and let $m,\xi,v$ be real with $1\le m\le C\log(2P)$ and $0\le v\le1$. Put
\[
 f(t)=\xi(t+v)^{-1/m},\quad F=\frac{|\xi|}{m}P^{-1/m},\quad
 \delta=\frac1{36}.
\]
Suppose $P^{1/2-\delta}\le F\le P^{1+\delta}$. Let $w$ be complex valued on the integers in $[P,2P)$ with $|w|\le1$. For any $L\ge1$ such that
\[
 1+\Var_P(w)\le LP^{1/3},\qquad
 \Var_P(w)=\sum_{P\le n<2P-1}|w(n+1)-w(n)|,
\]
and every subinterval $J\subseteq[P,2P)$, we have
\begin{equation}\label{fd2}
 \left|\sum_{n\in J\cap\mathbb Z}\Lambda(n)w(n)\ee(f(n))\right|
 \le LP^{1-\delta+\epsilon}.
\end{equation}
\end{proposition}

In particular, if at most $CP^{1/3}$ adjacent pairs differ, take $L=1+2C$. The threshold for $P$ is independent of $L$, the endpoints of $J$ and the sign of $\xi$.

\paragraph{Derivative estimates.}
If $g'$ is monotone in one band $[k+\eta,k+1-\eta]$ with $k\in\mathbb Z$ and $0<\eta<1/2$, then $\sum\ee(g(n))\ll1/\eta$ over the interval. Indeed the successive differences lie monotonically in the same band. Telescope the differences of $\ee(g(n))$ against $(\ee(g(n+1)-g(n))-1)^{-1}$. The latter has supremum and total variation $O(1/\eta)$ by the cotangent formula. On an interval of length $O(M)$, if $|g'|\ll D/M$ and $|g''|\asymp D/M^2$ with continuous second derivative, then
\begin{equation}\label{second}
 \sum\ee(g(n))\ll \sqrt D+M/\sqrt D\qquad(0<D\le M^2,\ M\ge1).
\end{equation}
For $D<1$ count trivially. Otherwise the parts within $\eta=\sqrt D/(4M)$ of integral derivative form $O(1+D/M)$ intervals of length $O(\eta M^2/D)$ each. Count the integers there and use the band bound elsewhere. This gives \eqref{second}, including truncated intervals.

\begin{proof}[Proof of Proposition~\ref{prime}]
Restrict $w$ to $J$ and extend it by zero. The two end jumps add at most $2$ to its variation. For each positive integer $d$, the sequence $n\mapsto w(dn)$ therefore has total variation at most $3LP^{1/3}$ by the triangle inequality.

Put $U=P^{1/5}$ and use subscripts $-$ and $+$ for restrictions to arguments at most $U$ and larger than $U$, respectively. Vaughan's identity for Dirichlet convolution gives
\[
 \Lambda=\Lambda_-+(\mu_{\rm M})_-*\log
 -(\mu_{\rm M})_-*\Lambda_-*\mathbf1
 +((\mu_{\rm M})_+*\mathbf1)*\Lambda_+ .
\]
This follows by expanding $\log=\Lambda*\mathbf1$ and using $\mu_{\rm M}*\mathbf1$ as the identity. The first term vanishes in our range. Fixed powers of divisor counts and logarithms cost $P^{o(1)}$ here. Indeed for each $\epsilon>0$, $a+1\le p^{a\epsilon}$ for all sufficiently large primes, and each remaining prime costs a bounded factor.

\emph{Type I.}
In the next two terms fix the short factor $d\le U^2$ and write $M=P/d\ge P^{3/5}$. It suffices to estimate the sum on arbitrary subintervals of the long factor, since partial summation then removes any logarithm at cost $O(\log P)$. For $g(x)=f(dx)$ one has $|g'|\asymp F/M$ and $|g''|\asymp F/M^2$. If $\sup |g'|<1/2$, the first derivative bound gives $O(M/F)$ on every subinterval. Partial summation against $w(dn)$ gives $O(LP^{1/3}M/F)$.

Otherwise $F/M\gg1$. Remove points with derivative within $\eta=P^{-\delta}$ of an integer. There are $O(F/M)$ exceptional intervals, each of length $O(\eta M^2/F)$, containing $O(M\eta+F/M)$ integers altogether. On each remaining band $I$ the unweighted partial sums are $O(1/\eta)$. Partial summation costs a factor at most one plus the variation of $w(dn)$ inside $I$. The bands are disjoint, so their combined contribution is
\[
 \ll (F/M+LP^{1/3})/\eta .
\]
Each estimate is $O(LMP^{-\delta})$. For instance $FP^{\delta}/M^2\le P^{1+2\delta-6/5}$. Summing over $d$ gives the required bound up to factors $P^{o(1)}$.

\emph{Type II.}
Split the last term into dyadic rectangles and interchange the variables if necessary. After absorbing $P^{o(1)}$ the sums have the form
\[
 \sum_{d\asymp M,\ n\asymp N}a_db_n w(dn)\ee(f(dn)),\qquad
 |a_d|,|b_n|\le1,\quad P^{1/5}\ll M\ll\sqrt P,\quad MN\asymp P .
\]
Partition the long variable into consecutive blocks of $H$ integers, allowing a shorter final block. Take
\[
 H=\left\lfloor\min\left(NP^{-1/3-\delta},\,NM^2P^{-4\delta}/F\right)\right\rfloor,
 \qquad T=FH/N .
\]
Then
\begin{equation}\label{blocks}
 H\gg P^{2\delta},\qquad P^{4\delta}\ll T\le M^2P^{-4\delta}.
\end{equation}
The candidates for $H$ are at least constant multiples of $P^{1/6-\delta}$ and $P^{1/5-5\delta}$, respectively. Both exponents exceed $2\delta$, so rounding costs at most a constant factor. The candidates for $T$ before rounding are at least constant multiples of $P^{1/6-2\delta}=P^{4\delta}$ and $P^{2/5-4\delta}$.

For each $d$ freeze $w(dn)$ at the first integer of each block $I$. The error on $I$ is bounded by $H$ times the variation of $w(dn)$ within the block. Summing first over disjoint blocks and then over $d$ gives a total error $O(LMP^{1/3}H)=O(LP^{1-\delta})$. Cauchy--Schwarz in $(d,I)$ bounds the squared frozen sum by
\begin{equation}\label{cs}
 \ll\frac{MN}{H}\sum_I\sum_{d\asymp M}
 \left|\sum_{n\in I} b_n\ee(f(dn))\right|^2.
\end{equation}
The weight and the product restriction have both disappeared from the square. In the entire rectangle $dn\asymp P$.

For a positive difference $h\le H$, set $G(d)=f(d(n+h))-f(dn)$. With $a=1/m$ and $(a)_k=a(a+1)\cdots(a+k-1)$,
\[
 \partial_n\partial_d^k f(dn)=
 \xi(-1)^k(a)_k n^{k-1}(dn+v)^{-a-k-1}(kv-a\,dn)
 \qquad(k=1,2).
\]
The last factor has fixed sign and magnitude $\asymp P/m$. Integrating in $n$ thus yields
$|G^{(k)}(d)|\asymp D_h/M^k$ with $D_h=Th/(mH)$. In particular the extra factor $1/m$ is present in both derivatives. By \eqref{blocks}, \eqref{second} applies. The diagonal in the double sum in \eqref{cs} contributes $O(MN)$ before the prefactor. There are $O(N)$ pairs at each positive difference, with negative differences contributing the conjugates. Summing the two terms of \eqref{second} over $h$ and dividing \eqref{cs} by $(MN)^2$ gives
\[
 \ll \frac1H+\frac{\sqrt{T/m}}M+\sqrt{m/T}
 \ll P^{-2\delta+o(1)}.
\]
Taking square roots and summing the $O((\log P)^2)$ dyadic rectangles gives $O_{C,\epsilon}(LP^{1-\delta+\epsilon/2})$ including the freezing error and the Type I terms. Absorbing the constant into $P^{\epsilon/2}$ proves \eqref{fd2}.
\end{proof}

\section{Fourier decay and sumsets}
\begin{proof}[Proof of Theorem~\ref{decay}]
Start at $k=1$ for $S=K$ and at the specified level $k$ for a section. Abbreviate $\nu_{j,S}$ to $\nu_j$. For $j>k$ put $m=3^j$ and $t=x^{-m}$. Write $D_{j,P}$ for the contribution of $P\le t<2P$, $P=2^l$, $l\ge0$, to $\widehat\nu_j(\xi)-\widehat\nu_{j-1}(\xi)$. Set
\[
 w(t)=\mathbf1_{\fl{t^{1/3}}\in\mathcal P_{j-1}(S)}.
\]
This indicator has $O(P^{1/3})$ pieces, separated by cubes. For large $P$, $\fl t$ occurs at level $j$ exactly when it is prime and $w(t)=1$. Indeed, a prime child of an occurring parent retains its prefix, and Lemma~\ref{short} ensures indefinite continuation from every sufficiently large child. The threshold for $P$ is independent of $j$. A nonzero block requires $2P\ge2^{m/3}$, so $9\le m\ll\log P$ for large $P$.

By \eqref{triple}, $R(\log t)=(\log t)R((\log t)/3)$. Changing variables gives, for all sufficiently large $P$,
\begin{equation}\label{diff}
 D_{j,P}=\int_P^{2P} w(t)a(t)
 \bigl(\log t\,\mathbf1_{\fl t\in\PP}-1\bigr)\ee(-\xi t^{-1/m})\,dt,
 \qquad
 a(t)=\frac{R((\log t)/3)}{m t^{1+1/m}} .
\end{equation}
Here and below $\|a\|_\infty+\Var(a)\ll P^{-1-1/m+o(1)}$ by \eqref{triple} and $\log R(\log P)=o(\log P)$. Write $F=|\xi|P^{-1/m}/m$ and $\delta=1/36$ as in Proposition~\ref{prime}.

\emph{Low frequencies, $F\le P^{1/2-\delta}$.}
On every subinterval the primitive of the parenthesis in \eqref{diff} measured from the left endpoint is $O(\sqrt P(\log P)^2)$ by \eqref{endpoint}. The two cut unit intervals cost $O(\log P)$ and replacing $\log t$ by $\log\fl t$ on full units costs $O(1)$ in total. The phase has variation $O(F)$, while $w$ has variation $O(P^{1/3})$. Since the exponential and $w$ have modulus at most one,
\[
 \Var\bigl(wa\,\ee(-\xi t^{-1/m})\bigr)
 \ll \|a\|_\infty(\Var(w)+F)+\Var(a).
\]
Integration by parts on the full block gives
\[
 |D_{j,P}|\ll P^{-1/2-1/m+o(1)}(P^{1/3}+F)
 \ll P^{-1/m-\delta+o(1)} .
\]

\emph{Middle frequencies, $P^{1/2-\delta}<F\le P^{1+\delta}$.}
Write $t=n+v$, $0\le v<1$. For fixed $v$ replace the prime weight by $\Lambda(n)$. The unweighted absolute error is $O(\sqrt P(\log P)^2)$, since each higher prime power has base at most $\sqrt{2P}$ and there are $O(\log P)$ possible exponents. The shifted indicator $w(n+v)$ changes only across cubes, so $\Var_P(w(\cdot+v))\ll P^{1/3}$ uniformly in $v$. Apply Proposition~\ref{prime} with $-\xi$, use partial summation for $a(n+v)$, and integrate over $v$. This costs $O(P^{-1/m-\delta+o(1)})$. For the constant term the derivative of the phase is monotone of magnitude $\asymp F/P$. Integration by parts on every piece costs $O(P^{1/3-1/m+o(1)}/F)$ in total, which suffices.

\emph{High frequencies and small blocks.}
For either stage, cut the block at every integer in $t$. On each active subinterval in the original variable $x$, its density is nonincreasing and bounded by $R(\log(2P))$. Indeed the argument of $R$ lies between $\log 2$ and $\log(2P)$, and $\Phi'$ is positive there since $\log 2>1/\sqrt3$. Integration by parts against $\ee(-\xi x)$ costs at most $2R(\log(2P))/|\xi|$ on each such interval. Hence for $\xi\ne0$,
\[
 |D_{j,P}|\le 4P R(\log(2P))/|\xi|.
\]
For $F>P^{1+\delta}$ this gives $|D_{j,P}|\ll P^{1-1/m+o(1)}/F$. The absolute bound $2R(\log(2P))P^{-1/m}$ follows from the length of the block in $x$. Together these estimates handle every bounded $P$, including any exceptions to \eqref{diff}.

For $|\xi|\ge2$ and $0<\alpha<1/37$, all three bounds give
\begin{equation}\label{margin}
 |\xi|^\alpha |D_{j,P}|
 \ll P^{-\delta+\alpha(1+\delta)-(1-\alpha)/m+o(1)}.
\end{equation}
Indeed in the first two ranges $|\xi|\le mP^{1+\delta+1/m}$. In the last use $|\xi|=mFP^{1/m}$ and $F^{\alpha-1}\le P^{(1+\delta)(\alpha-1)}$. The saving $\delta-\alpha(1+\delta)=(1-37\alpha)/36$ is strictly positive.

Write $n=j-k-1\ge0$. On nonzero blocks, $l+1\ge m/3=3^{j-1}$ gives $l\ge n$, so write $l=n+b$ with $b\ge0$. Put $\eta=(1-37\alpha)/36$ and $q=2^{-\eta/3}$. Absorbing the $o(1)$ in \eqref{margin} gives
\[
 |D_{j,P}|\ll_\alpha (1+|\xi|)^{-\alpha}q^{n+b}.
\]
This also holds for $|\xi|<2$ by the low-frequency estimate and the bounds on small blocks. The double series of majorants sums to $O_\alpha((1+|\xi|)^{-\alpha}/(1-q)^2)$.

For $K$, the initial stage has $m=3$. Its transform on each dyadic block has modulus at most
\[
 R(\log(2P))\min(P^{-1/3},2P/|\xi|),
\]
using the absolute bound at zero. Multiplying by $(1+|\xi|)^\alpha$ and separating $|\xi|\le P^2$ from $|\xi|>P^2$ bounds this by $O(P^{-1/3+2\alpha+o(1)})$, summable over dyadic $P$. For a section, the starting measure has a monotone density on a single cylinder and its transform is $O_S((1+|\xi|)^{-1})$. Telescoping the differences and applying the weak convergence of Theorem~\ref{exact} proves the assertion for each $S$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{sums}]
We take $\dim_F S$ to be the supremum of $s\in[0,1]$ for which some probability measure with topological support contained in $S$ has Fourier decay of order $s/2$. Take $T=S$ if $S$ is a section and choose a nonempty first section $T$ if $S=K$. Then $T$ is compact. Put $\mu=\nu_T$. By Theorem~\ref{decay}, the probability $\mu/\mu(T)$ has the required decay for $s=2\alpha$ whenever $0<\alpha<1/37$. This proves the dimension bound.

Fix $0<\epsilon<\alpha<1/37$. For any interval $J$ of length $0<r\le1$,
\[
 \mu(J)\ll_{T,\epsilon}r^{1-\epsilon}.
\]
Indeed, $\mu$ is a restriction of the measure on a first section. Apply Proposition~\ref{sharp} and the measure identification for small $r$, using $h(r)=o(r^{1-\epsilon})$. For the remaining lengths use finiteness.

For a proof of the mean square estimate by smoothing, see \cite[\S3.8, pp.~44--45, following (3.52)]{Mattila}. Here we use the Fourier transform of the indicator of $[-U,U]$. Let $\sigma$ be the image of $\mu\times\mu$ under $(x,y)\mapsto x-y$. Integrating the bound for $\mu(J+y)$ in $y$ gives the same estimate for $\sigma(J)$. By Fubini,
\[
 \int_{-U}^U|\widehat\mu(\xi)|^2\,d\xi
 =\int K_U(t)\,d\sigma(t),\qquad
 K_U(t)=\int_{-U}^U\ee(-t\xi)\,d\xi.
\]
We have $|K_U(t)|\le2U$ and, for $t\ne0$, $|K_U(t)|\le1/(\pi|t|)$. Take $U=2^l$, $l\ge0$. The range $|t|\le 1/(2U)$ contributes $O(U^\epsilon)$ and $|t|>1/2$ contributes $O(1)$. On $2^{-k-2}<|t|\le2^{-k-1}$ the kernel is $O(2^k)$ and the mass is $O(2^{-k(1-\epsilon)})$. Summing over $0\le k<l$ gives
\[
 \int_{-U}^U|\widehat\mu(\xi)|^2\,d\xi\ll_{T,\epsilon} U^\epsilon .
\]
Use Theorem~\ref{decay} on one factor and this bound at radius $2U$ on the other two. Then
\[
 \int_{U\le 1+|\xi|<2U}|\widehat\mu(\xi)|^3\,d\xi
 \ll_{T,\alpha,\epsilon} U^{\epsilon-\alpha}.
\]
The sum over $l\ge0$ converges. Thus $\widehat{\mu^{*3}}=(\widehat\mu)^3$ is integrable and its inverse Fourier transform $f$ is continuous. For every smooth compactly supported $\phi$, Fubini and Fourier inversion give
\[
 \int\phi(x) f(x)\,dx
 =\int\widehat\phi(-\xi)\widehat{\mu^{*3}}(\xi)\,d\xi
 =\int\phi\,d\mu^{*3}.
\]
Hence $f$ is a density of the nonzero positive measure $\mu^{*3}$. It is positive somewhere and vanishes off the compact set $3T$ carrying the measure. Thus $3T$ contains an open interval. Translating it by $(n-3)x_0$ for any $x_0\in T$ gives an open interval in $nS$.
\end{proof}

\section{Formal verification}\label{lean}
\setlength{\emergencystretch}{2em}
The \href{https://github.com/ixixi/mills-hausdorff-fourier/tree/paper-20261224}{Lean sources and verification commands} use Lean 4.35.0 and mathlib at revision \code{56a00585}. In the namespace \code{MillsMeasure}, index $n=0$ means $j=1$. The predicate \code{Admissible} selects $K$ and all nonempty sections. \code{MillsReview/Challenge.lean} states the gauge mass and its level limit, Fourier decay and the interval assertion for every $n\ge3$ using only mathlib definitions. For the weak convergence and Fourier dimension conclusions see \code{theorem\_1\_1} and \code{corollary\_1\_3} in \code{Statements.lean}.

\paragraph{Arithmetic.}
The theorem \code{schoenfeld} combines the two upstream theorems cited in Section~1, using $73.2=366/5$ for the threshold. For real endpoints $366/5\le X\le Y$, the lemmas \code{theta\_interval} and \code{prime\_count\_bounds} estimate the weighted and unweighted counts on $(X,Y]$. The Lean gauge proof uses these estimates in place of \cite[Corollary 1.3]{GM}. We use \href{https://github.com/ChironTheCentaur/rh-lab-mills/tree/36de9012904ae207add5febbd9c120a1a64f20f5}{\code{MillsUncond.mills\_exists'}} for nonemptiness and \href{https://github.com/ixixi/mills-analytic-rigidity/tree/e095ed4fa39445c3ab73e4965e67dbfd3c7763da}{\code{MillsRigidity.primeDiameter}} for the sieve estimate at large diameters (see also \href{https://doi.org/10.5281/zenodo.25584571}{doi:10.5281/zenodo.25584571}).

\paragraph{Exact measure.}
The statement \code{theorem\_1\_1} uses \code{Measure.mkMetric} with the constant extension of $h$. The formal construction takes simultaneous weak limits of finite atomic measures along a common ultrafilter. The descendant mass limits ensure consistency. For the sharp bound, an interval meeting just one child passes its entire mass to that child. A positive mass cannot persist down a single branch. At a split, \code{Regular.two\_hits} controls the mass at each scale. The theorems \code{exact\_prefix} and \code{exact\_gauge} identify the restricted measures. Weak convergence in Theorem~\ref{exact} holds along the full sequence. In the original variable, \code{original\_section} gives positivity and finiteness. The two inequalities follow from \code{compare\_original} and \code{paperMeasure\_eq}.

\paragraph{Fourier analysis.}
The estimate \code{proposition\_4\_1} uses the variation on adjacent pairs within the original interval. The proof applies \code{real\_mangoldt} after truncation and handles negative frequencies by conjugation. The specialization \code{few\_changes} applies to the parent indicators. For \code{theorem\_1\_2}, the formal proof rewrites \eqref{diff} on the shifted integer grid and bounds the centered sums before integrating in the shift. It concludes with the integral of $\exp(-2\pi i x\xi)$ against the restricted gauge measure.

For Corollary~\ref{sums}, \code{fourier\_average} bounds the integral of the squared modulus over $[-2^k,2^k]$. The lemma \code{section\_cube} takes $\epsilon=1/80$ and $\alpha=1/40$. The statement \code{corollary\_1\_3} uses probability measures with topological support in $S$ to define Fourier dimension. For each $n\ge3$ it gives an open interval and represents each point in it by a sum indexed by \code{Fin n} with all summands in $S$.

For the results of this paper we built the root module and checked the types and axiom dependencies of 460 public theorems. The only axioms reported were \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

\paragraph{Acknowledgments and AI assistance.}
We thank the authors of the Lean libraries cited above. Yuri Odagiri supplied the research notes and directed the project. OpenAI Codex (GPT-6) developed the manuscript from those notes, checked references and estimates, and wrote and tested the Lean proofs in the accompanying repository. During revision, Codex proposed and proved the three-summand conclusion of Corollary~\ref{sums}.

\end{document}